\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\ifdefined\DeclareUnicodeCharacter\DeclareUnicodeCharacter{2009}{\,}\fi
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype,xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Thermal control and the limits of scalar dissipation inference},pdfauthor={Mark Gladden},pdfsubject={C168 / MX009-01, research manuscript}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\DeclareMathOperator{\TV}{TV}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\sech}{sech}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}

\newcommand{\Ucirc}{\mathrm U}

\title{Thermal control and the limits of scalar dissipation inference}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{11 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
Exact scalar distinguishability need not imply uniform inference of reference dissipation with finite resources. We construct a bounded nonlinear diffusion family whose reference entropy production tends to $1/600$, while its fixed-horizon scalar-path relative entropy from a reversible comparator is $O(k^{-2})$ under bounded force and arbitrary bounded deterministic temperatures. Adapted reciprocal-temperature variation gives a separate resource obstruction. A known-frequency noisy thermal controller restores a scalar testing signal. For stationary circle Brownian phase, every bounded causal controller using arbitrary noisy observation history satisfies $|\beta|\leq\alpha\min(1,\sqrt{R D(Q\Vert\mathrm U)})$, where $R$ is the fast sampling rate. Centered Gaussian phase variance $v$ admits $\beta\geq\alpha/16$ with rate $1024e^v$, memory $\lceil16e^v\rceil$ and a specified operational-linear actuator. A uniform physical join preserves a nonzero scalar testing gap for any finite-per-$k$ noise sequence when those costs are paid. At insufficient information rate, the oscillatory-force occupation vanishes; full-record erasure still requires the stronger total-channel-information condition. We separate these statistical claims from conditional exact rigidity and from the limited deterministic Lean coverage.
\end{abstract}
\vspace{0.5em}
\begin{center}\footnotesize The stochastic results have analytic proofs. The inherited Lean evidence covers only conditional finite and algebraic statements; see Section~\ref{sec:formal}.\end{center}
\vspace{0.6em}]

\section{Introduction}
A scalar record can hide irreversible currents in unobserved coordinates. The experimental question is not only whether a hidden entropy-production rate is uniquely determined by ideal data, but also which controls and measurements make it distinguishable with limited resources. These questions have different quantifiers. Equality of every exact controlled law is a uniqueness premise; reliable estimation requires separation in the laws available to a finite experiment.

Lucente, Baldassarri, Puglisi, Vulpiani and Viale~\cite{lucente2022} explain the scalar Gaussian obstruction and recover information using selective bath-temperature changes in linear examples. Their discussion notes that proportional changes of all bath temperatures can leave the linear ambiguity unresolved, while their Brownian-gyrator reconstruction changes one bath. The actuator studied here changes the noise temperature of all coordinates together. Hidden-variable thermodynamics and the limitations of reduced descriptions are developed by Busiello, Ciarchi and Di Terlizzi~\cite{busiello2024} and by Dechant and Kanazawa~\cite{dechantKanazawa2026}. Positive inference results remain important: the CYNAR construction of Baiesi and Di Terlizzi~\cite{baiesiDiTerlizzi2026} supplies partial-coordinate lower bounds under its stationary constant-diffusion assumptions. An obstruction to uniform recovery of total hidden dissipation does not make such bounds uninformative.

We study a calibrated scalar force port and a global noise-temperature actuator. A single bounded nonlinear family connects three results: uniform scalar-path information bounds, a phase-informed test with separation at a growing resource scale, and an information restriction under which separation vanishes. The target throughout is the \emph{uncontrolled reference} entropy production. The response of the controlled process is a testing device, not another formula for that target.

The proof uses established ingredients. In particular, Hartmann, Neureither and Sharma~\cite[Theorem 2.9]{hartmann2020} introduce an auxiliary joint process retaining the hidden coordinate, change only the visible drift by Girsanov, and project to an observed law. We use that architecture and supply the oscillatory cancellation for the present microscopic pair. Their path-space comparison is between the observed coordinate of the full dynamics and effective dynamics; the bound here compares observed laws of two controlled microscopic models.

Oscillatory feedback corrections in multiscale control appear in Hartmann, Latorre, Zhang and Pavliotis~\cite[Section 3.2, Eqs. (45)--(46)]{hartmann2014}. Abdulle, Garegnani, Pavliotis, Stuart and Zanoni~\cite[Theorems 3.18--3.20]{abdulle2021} prove, under their hypotheses, that their filtered-data estimators recover homogenized drift and diffusion for vanishing power-law widths asymptotically larger than the squared microscopic spatial scale. For smaller power-law widths, their drift estimator recovers the unhomogenized drift coefficient. These results take the long-time limit before the small-scale limit; the cited theorem statements leave equality at the squared scale untreated. Here the observation horizon is fixed. The auxiliary-process method and squared microscopic scale are established ingredients; we combine them with reference dissipation, uniform scalar-path bounds and a specified noisy thermal experiment in one family.

The role of memory sharpens the resource question. Circular filtering already relates weak observation strength to Fisher information per unit time~\cite{kutschireiter2022}, and Bayesian filtering can remove a naive noise cutoff~\cite{saha2022}. We prove an all-history first-harmonic bound, a matching-order sampling construction and a physical join uniform in the growing register dimension. The construction's exponential rate is not presented as a new general information principle or a universal identification threshold.

Section~\ref{sec:model} fixes the target and observation model. Sections~\ref{sec:family}--\ref{sec:bounds} give the family and path-information obstruction. Sections~\ref{sec:positive}--\ref{sec:erasure} give the memoryless noisy baseline, channel erasure and the sampling-clock distinction. Sections~\ref{sec:filtering}--\ref{sec:occupation-obstruction} establish the all-history information bound, uniform finite-memory realization and the remaining occupation-versus-statistical gap. Section~\ref{sec:exact} states conditional exact rigidity. Longer proofs are in the appendices.

\section{Experiments and the reference target}\label{sec:model}
The physical state $Z\in\R^n$ has only coordinates even under time reversal. With unit mobility, the controlled It\^o equation is
\begin{equation}\label{eq:model}
 dZ_t=[F(Z_t)+e_1a_t]dt+\sqrt{2\theta_t}\,dW_t,
 \qquad X_t=(Z_t)_1.
\end{equation}
The calibrated temperature changes the noise, not $F$. At a specified reference temperature $\theta_{\rm ref}$, let $p$ be a positive stationary density. Define the reference current and entropy-production rate by
\begin{equation}\label{eq:epr}
 j=pF-\theta_{\rm ref}\nabla p,\qquad
 \sigma(F,p)=\frac1{\theta_{\rm ref}}\int\frac{|j|^2}{p}\,dz.
\end{equation}
This convention does not include the energy or entropy cost of the controller. Unless stated otherwise, every run starts afresh from its reference density, independently of an optional controller seed $S$.

For the statistical bounds we fix $T<\infty$, $U<\infty$ and $0<\theta_-\leq\theta_+<\infty$ before $k$ grows, and impose $|a_t|\leq U$ and $\theta_-\leq\theta_t\leq\theta_+$. A causal policy has the form
\begin{equation*}
 (a_t,\theta_t)=\pi_t(X_{[0,t]},S),\qquad
 \mathcal G_t^X=\sigma(S,X_s:0\leq s\leq t),
\end{equation*}
with the same model-independent nonanticipating functional and seed law under both hypotheses. The controls are progressively measurable for this observed-history filtration. The seed is independent of the initial physical state and driving Brownian motion. No hidden-coordinate, driving-noise or additional state-dependent input is allowed. This is the same functional, not a realized schedule copied between hypotheses. Admissibility also requires weak uniqueness, nonexplosion and the auxiliary construction below. Predictable versions are used in stochastic integrals, including left limits for jump controls.

Whenever a policy depends on $k$, $P_0$ and its scalar projections use the same $k$-dependent policy functional as $P_k$; the suppressed index does not denote a fixed uncontrolled comparator.

For a sampled noisy policy, independent pre-generated sensor marks may be adjoined to the mathematical seed for this general bound and projected out afterward. This does not grant them to the implemented controller: it receives only the specified readings. In Section~\ref{sec:erasure}, the policy seed is separate from the unobserved sensor errors; those errors are not included in the testing record. The explicit sampled policy satisfies the stated well-posedness requirements.

We write $D(P\Vert Q)$ for relative entropy and $\TV(P,Q)=\sup_A|P(A)-Q(A)|$, so $\TV\leq\sqrt{D/2}$. The scalar record may contain the entire continuous path. Restrictions on \emph{controller inputs} in Section~\ref{sec:erasure} do not restrict the final tester to the same data.

\section{One bounded nonlinear family}\label{sec:family}
Set $Z=(x,y)$, $\varepsilon=1/10$, and
\begin{equation}\label{eq:family}
\begin{aligned}
 V&=2\log\cosh(x+y)+\log\cosh(x-y),\\
 p&=\pi^{-1}\sech^2(x+y)\sech(x-y),\\
 f&=-\nabla V,\qquad q(y)=\tanh y,\\
 \psi_k&=(\varepsilon/k)pq\sin(kx),\qquad k\in\mathbb N_{>0},\\
 b_k&=p^{-1}(\partial_y\psi_k,-\partial_x\psi_k),
 \qquad F_k=f+b_k.
\end{aligned}
\end{equation}
The reversible comparator is $F_0=f$, defined separately; it is not the formula at $k=0$. Explicitly,
\begin{equation}\label{eq:b}
\begin{aligned}
 b_{k,x}&=\frac{\varepsilon}{k}(q'-qV_y)\sin(kx),\\
 b_{k,y}&=-\varepsilon q\cos(kx)
             +\frac{\varepsilon}{k}qV_x\sin(kx).
\end{aligned}
\end{equation}
The weighted divergence-free construction and symmetric/antisymmetric generator decomposition are standard tools in nonreversible sampling; see Duncan, Leli\`evre and Pavliotis~\cite{duncan2016}.

\begin{proposition}[Reference properties]\label{prop:family}
Every finite $k$ has bounded globally Lipschitz analytic drift, invariant density $p$ at $\theta_{\rm ref}=1$, and
\begin{equation}\label{eq:resources}
\begin{aligned}
 |F_k|&\leq\sqrt{10}+4\sqrt2\,\varepsilon<3.728,\\
 \|P_t^kv\|_{L^2(p)}&\leq e^{-t/4}\|v\|_{L^2(p)}\quad(\E_pv=0),\\
 \sigma_0&=0,\qquad \sigma_k=\E_p|b_k|^2\longrightarrow\frac1{600}.
\end{aligned}
\end{equation}
All models have a common global deterministic reset, are observable and weakly reachable, admit dense positive-word preparation, and have a single-future observation chart on a dense open set. Their spatial derivative bounds are not uniform in $k$.
\end{proposition}
\begin{proof}
Put $r=x+y$ and $s=x-y$. Under $p$, these variables are independent with densities $\sech^2r/2$ and $\sech s/\pi$. Mixed partial cancellation gives $\nabla\cdot(pb_k)=0$, hence $j_k=pb_k$. The component bounds are $|b_{k,x}|\leq4\varepsilon/k$ and $|b_{k,y}|\leq\varepsilon+3\varepsilon/k$. A product-density Poincar\'e estimate gives $\Var_pv\leq4\E_p|\nabla v|^2$. The current term is antisymmetric in $L^2(p)$, proving the contraction in \eqref{eq:resources}.

Both scalar marginals are $\sech^2t/2$. Thus $\E_pq^2=1/3$. The subleading terms in \eqref{eq:b} vanish in $L^2(p)$ and the Riemann--Lebesgue lemma gives $\E_p[q^2\cos^2(kX)]\to1/6$. This proves the EPR limit. Appendix~\ref{app:family} proves the reset and realization properties. For example, $\partial_xb_{k,y}$ has a term $\varepsilon kq\sin(kx)$, displaying the unconstrained spatial resource.
\end{proof}

Each finite alternative is distinguishable even without intervention. For the stationary covariance $C_k(t)=\E_p[X_tX_0]$, self-adjointness of $L_0$ and antisymmetry of $b_k\cdot\nabla$ give
\begin{equation}\label{eq:curvature}
 C_k''(0+)=\frac{11}{6}-\E_pb_{k,x}^2<\frac{11}{6}=C_0''(0+).
\end{equation}
The strict discrepancy is $O(k^{-2})$, while total reference dissipation does not vanish (Fig.~\ref{fig:family}). This is statistical instability, not an exact scalar cloak.
\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{figure1_family.pdf}
\caption{The same reference family retains total dissipation while its passive covariance-curvature signature decreases. Points use the retained deterministic quadrature on $|r|,|s|\leq24$ with spacing $0.0125$; lines join points. The dashed EPR limit is analytic. Grid refinement is a diagnostic, not an interval certificate. The visible quantity is $\E_pb_{k,x}^2$, not scalar-path KL or an estimated EPR.}\label{fig:family}
\end{figure}

\section{Scalar path information bounds}\label{sec:bounds}
Let $P_i^{X,S}$ be the law of the scalar path and seed under the common preparation $p$.
\begin{theorem}[Fixed-resource opacity]\label{thm:opacity}
For the family \eqref{eq:family}, at fixed $T,U,\theta_-,\theta_+$ there is a constant $C$, independent of $k$ and the admissible observed-history policy of Section~\ref{sec:model}, with the following properties.
\begin{enumerate}
\item For arbitrary bounded observed-history force feedback and deterministic measurable temperature,
\begin{equation}\label{eq:KLdet}
 D(P_0^{X,S}\Vert P_k^{X,S})\leq Ck^{-2}.
\end{equation}
No temperature variation or switch-count bound is required.
\item If $h=1/\theta$ is $\mathcal G^X$-adapted c\`adl\`ag finite variation and $\E_0\Var_{[0,T]}(h)^2\leq B_k^2$, then
\begin{equation}\label{eq:KLadapt}
 D(P_0^{X,S}\Vert P_k^{X,S})
 \leq C\bigl(k^{-2}+B_k^2k^{-4}\bigr).
\end{equation}
\end{enumerate}
In particular, $B_k=o(k^2)$ implies scalar-path TV convergence to zero.
\end{theorem}
The expectation budget is under the comparator. A deterministic pathwise budget suffices. Constants may deteriorate when $T,U$ or the temperature range changes. The result is not uniform over growing horizons.

\subsection{The auxiliary hidden coordinate}
Following the auxiliary-process architecture of Hartmann, Neureither and Sharma~\cite[proof of Theorem 2.9]{hartmann2020}, work under a reference measure $R$ with the comparator $(X,Y)$ and define
\begin{equation}\label{eq:hybrid}
 d\bar Y_t=F_{k,y}(X_t,\bar Y_t)dt+
          \sqrt{2\theta_t}\,dW_t^y,\qquad \bar Y_0=Y_0.
\end{equation}
Both equations use $\pi_t(X_{[0,t]},S)$. The visible comparator still depends on $Y$, not $\bar Y$, but neither hidden coordinate is a controller input. The enlarged filtration used for It\^o calculations is a proof device, not an additional sensor. For $g_t=q(\bar Y_t)\cos(kX_t)$, It\^o's formula yields
\begin{equation}\label{eq:g}
 dg_t=(-\theta_tk^2g_t+R_t)dt+dM_t,
\end{equation}
where
\begin{equation*}
 R_t=(q'F_{k,y}+\theta_tq'')\cos(kX_t)
 -kq(f_x(X_t,Y_t)+a_t)\sin(kX_t).
\end{equation*}
Uniformly, $\E_R|R_t|^2\leq C(1+k^2)$ and $d\langle M\rangle_t\leq C(1+k^2)dt$. Only bounded force amplitude is used.

For deterministic temperature define, for fixed $t$,
\begin{equation}\label{eq:corrector}
 A_t(s)=\int_s^t\exp\!\left[-k^2\int_s^r\theta_\ell d\ell\right]dr.
\end{equation}
It is deterministic, $0\leq A_t\leq(\theta_-k^2)^{-1}$, and $A_t'-\theta k^2A_t=-1$. Integrating $d(A_tg)$, then using Cauchy--Schwarz and It\^o isometry, gives
\begin{equation}\label{eq:cancel}
 \sup_{t\leq T}\E_R\left|\int_0^tg_sds\right|^2\leq Ck^{-2}.
\end{equation}
This is a supremum of expectations, not an expectation of a supremum. The $O(k^{-1})$ remainder in $b_{k,y}$ and integral Gronwall give $\sup_t\E_R|\bar Y_t-Y_t|^2\leq Ck^{-2}$. No derivative of $b_k$ enters this Gronwall bound.

For adapted temperature, \eqref{eq:corrector} would depend on the future and is invalid as an It\^o integrand. Instead, finite-variation integration by parts gives
\begin{equation}\label{eq:ibp}
\begin{aligned}
 \int_0^tg_sds=\frac1{k^2}\bigg[&h_0g_0-h_tg_t+\int_0^tg_sdh_s\\
 &+\int_0^th_sR_sds+\int_0^th_{s-}dM_s\bigg].
\end{aligned}
\end{equation}
There is no covariation term because $g$ is continuous and $h$ has finite variation. The same second-moment estimate now has bound $C(k^{-2}+B_k^2k^{-4})$, as does $\sup_t\E_R|\bar Y_t-Y_t|^2$.

\subsection{A visible-only likelihood change}
The visible mismatch is
\begin{equation*}
 \Delta_t=f_x(X_t,Y_t)-f_x(X_t,\bar Y_t)-b_{k,x}(X_t,\bar Y_t).
\end{equation*}
It is bounded. Tilt only $W^x$ by the exponential martingale $L$ with integrand $-\Delta/\sqrt{2\theta}$. Novikov follows from boundedness and $\theta_->0$. Under $P=L_TR$, the vector $(W^x+\int_0^\cdot\Delta_s/\sqrt{2\theta_s}\,ds,W^y)$ is Brownian in the enlarged proof filtration. Substitution gives the alternative drift for $(X,\bar Y)$, while the controls remain $\pi_t(X_{[0,t]},S)$, the \emph{same policy functional}. They never use the comparator-only $Y$. The identity $\E_R[L_T\mid Z_0,S]=1$ preserves the initial product law of $p$ and the seed; the new Brownian vector is independent of that initial field. Weak uniqueness identifies the controlled alternative law. Projection then gives
\begin{equation}\label{eq:girsanov}
 D(P_0^{X,S}\Vert P_k^{X,S})\leq D(R\Vert P)
 =\E_R\int_0^T\frac{\Delta_t^2}{4\theta_t}dt.
\end{equation}
The Lipschitz constant of the fixed $f_x$ and the bound $|b_{k,x}|\leq4\varepsilon/k$ prove Theorem~\ref{thm:opacity}. A full-state drift comparison would retain an order-one hidden contribution and would not prove this result.

\subsection{Testing and variation consequences}
For $N$ independently reset runs, with later policies chosen from earlier records and uniform conditional per-run budgets, the chain rule gives $N$ times the one-run bound. If $K_{N,k}=NC(k^{-2}+B_k^2k^{-4})$, every test has maximum error at least
\begin{equation}\label{eq:test}
 \frac12\left(1-\sqrt{K_{N,k}/2}\right)_+.
\end{equation}
For large $k$, $\sigma_k$ is bounded below by a fixed positive constant. Thresholding a uniformly accurate EPR estimate would contradict \eqref{eq:test} when $k$ is unrestricted relative to the experimental budget. This rules out uniform recovery on this family, not pointwise consistency with increasing time or under stronger regularity priors.

A bounded-command actuator $\dot h=r_k(m-h)$ has $\Var(h)\leq C_Tr_k$; thus $r_k=o(k^2)$ is opaque within this class. Large variation alone is not sufficient for success: arbitrarily rapid deterministic temperature switching remains covered by \eqref{eq:KLdet}. Force-feedback opacity is also family-specific. Cocconi, Knight and Roberts~\cite{cocconi2023} demonstrate useful position-history feedback for other hidden-activity models.

\section{A noisy thermal experiment}\label{sec:positive}
We next exhibit a known-pair test. Its controller knows $k$ and receives fresh noisy circular phase readings, not a continuous exact position stream. The microscopic precision and growing response requirements are part of the statement.

Fix $0<\alpha<1/2$, $\lambda,c>0$, and $h_0\in[1-\alpha,1+\alpha]$. Set $a_t=0$ and define the operational clock and sampling times by
\begin{equation}\label{eq:clock}
 u(t)=\int_0^t h_s^{-1}ds,\qquad
 t_n=\inf\{t:u(t)=nc/k^2\}.
\end{equation}
At $t_n$, receive $\Psi_n=(kX_{t_n}+E_n)\bmod2\pi$, set $m_n=1+\alpha\cos\Psi_n$, and hold that command while
\begin{equation}\label{eq:actuator}
 \dot h_t=\lambda k^2(m_n-h_t),\qquad \theta_t=1/h_t.
\end{equation}
The marks $E_n$ are IID and independent of initial state and driving noise. The controller has exact access to its actuator state and operational clock. Let $\rho=\E\cos E$. For centered wrapped Gaussian phase noise of variance $v$, $\rho=e^{-v/2}$ and raw positional uncertainty is $\sqrt v/k$.

\begin{theorem}[Noisy operational-clock separation]\label{thm:positive}
The frozen operational cell of \eqref{eq:clock}--\eqref{eq:actuator} has a unique stationary suspension law $\nu$. With physical occupation law $\mu=h\nu$, define $\beta=\nu(h\cos\phi)=\mu(\cos\phi)$, where $\phi$ is the current true phase. Then
\begin{equation}\label{eq:normalization}
 \nu h=1,\qquad \mu(1/h)=1,
\end{equation}
\begin{equation}\label{eq:response}
 \left|\beta-\frac{\alpha\rho\lambda(1-e^{-c})}{2(1+\lambda)c}\right|
 \leq\frac{4\alpha^3}{1-4\alpha^2}.
\end{equation}
On every fixed horizon the controlled pair converges weakly to diffusions with generators
\begin{equation}\label{eq:effective}
 L_0=\Delta+f\cdot\nabla,\qquad
 L_\beta=L_0-\varepsilon\beta q(y)\partial_y.
\end{equation}
For $\alpha=1/10$, $\lambda=c=1$, $v=1$, one has $\beta>29/6000$. For sufficiently small fixed $t>0$,
\begin{equation}\label{eq:separation}
 \liminf_{k\to\infty}\TV(P_k^X,P_0^X)
 \geq\frac{\varepsilon\beta c_Wt^2}{8}>0,
 \quad c_W=\frac{5\pi}{2}-\frac{116}{15}.
\end{equation}
Actual sample count and variation satisfy, in probability and every finite $L^p$,
\begin{equation}\label{eq:costs}
 \frac{N_T}{k^2}\to\frac Tc,\qquad
 \frac{\Var_{[0,T]}h}{k^2}\to Tv_{\rm act},\qquad
 |\beta|\leq v_{\rm act}\leq2\alpha\lambda.
\end{equation}
\end{theorem}
Finite response means finite at each $k$, not uniformly bounded as $k\to\infty$. Fixed $v$ requires order-$1/k$ positional precision. The theorem does not infer an unknown frequency or reconstruct a general reference EPR.

\subsection{The cell and its physical occupation law}
In operational time, $dZ=hF_i\,du+\sqrt2\,dB$ and $\theta=1/h$ obeys $d\theta/du=\lambda k^2(1-m\theta)$. This gives a recursive strong construction at deterministic $u$-sample times. Physical time is recovered by $t(u)=\int_0^uh_sds$.

Freeze the slow drift and set $s=k^2u$. The phase has generator $\partial_\phi^2$. If $\Phi_n$ is its boundary value and $0\leq r\leq c$,
\begin{equation}\label{eq:cell}
\begin{aligned}
 m_n&=1+\alpha\cos(\Phi_n+E_n),\\
 \theta(nc+r)&=m_n^{-1}+(\theta_n-m_n^{-1})e^{-\lambda m_nr},\\
 \Phi_{n+1}&=\Phi_n+\sqrt{2c}\,G_n\pmod{2\pi}.
\end{aligned}
\end{equation}
The circle heat kernel has a strictly positive minimum, and the actuator map contracts by at most $e^{-\lambda(1-\alpha)c}$. Phase coupling followed by common future marks gives a unique stationary skeleton. Adjoining uniform age in $[0,c)$ gives $\nu$. Its phase and actuator are correlated; the periodic age coordinate is not asserted to mix.

Clock reweighting is standard; see Bertazzi and Vasdekis~\cite{bertazzi2025}. The essential model-specific normalization follows because $\log\theta$ is continuous through refreshes and
\begin{equation*}
 0=\nu[(\log\theta)']=\lambda\nu(h-m),\qquad \nu m=1.
\end{equation*}
The sampled phase is uniform and its new mark independent, so $\nu h=1$ and $\mu=h\nu$. This proves exact unit effective diffusion in \eqref{eq:effective}, rather than only a first-order approximation to it.

\subsection{Response and a bounded scalar witness}
Let $C(s)=\cos(\Phi_{\lfloor s/c\rfloor}+E_{\lfloor s/c\rfloor})$. On its stationary driving law define the causal operator
\begin{equation*}
 (\mathcal T_Cv)(s)=\lambda\int_0^\infty e^{-\lambda r}C(s-r)v(s-r)dr.
\end{equation*}
It has sup norm at most one. The stationary equation is $\theta=1-\alpha\mathcal T_C\theta$. Its uniformly convergent expansion can be inverted for $|\alpha|<1/2$:
\begin{equation*}
 h=1+\sum_{n\geq1}\alpha^nH_n,\quad
 H_1=\mathcal T_C1,\quad |H_n|\leq2^{n-1}.
\end{equation*}
There are $2^{n-1}$ ordered compositions of $n$ in the inverse series. A common phase shift by $\pi$ removes even terms in $\nu(H_n\cos\phi)$. Summing the remaining tail gives the right side of \eqref{eq:response}. Expectations here are on an $\alpha$-independent phase/mark driving law; the changing physical weight is already inside $h\cos\phi$.

The leading coefficient must average the \emph{current} phase over the whole held cell. The first-order filter $H_1'=\lambda(C-H_1)$ has boundary correlation
\begin{equation*}
 R=e^{-(1+\lambda)c}R+e^{-c}(1-e^{-\lambda c})\rho/2.
\end{equation*}
Its correlation at age $r$ is $e^{-(1+\lambda)r}R+(1-e^{-\lambda r})e^{-r}\rho/2$. Integrating in $r$ gives $\rho\lambda(1-e^{-c})/[2(1+\lambda)c]$. This distinguishes sensor coherence, actuator response and sample-age attenuation. Cao, Feito and Touchette~\cite[Sections 2 and 4]{cao2009} study noisy sign-based control of a flashing Brownian ratchet and discuss filtering past measurements. Here the held circular reading and actuator response give the displayed coefficient; the explicit remainder provides a positive lower bound for the stated parameters. Appendix~\ref{app:response} shows the age comparison and arithmetic.

For $g(x)=\tanh x$, $\eta=\varepsilon\beta$, and common initial $p$, the effective two-time expectations obey
\begin{equation}\label{eq:witness}
 \E_\eta[g(X_0)g(X_t)]-\E_0[g(X_0)g(X_t)]
 =-\eta c_Wt^2/2+O(|\eta|t^3).
\end{equation}
The remainder is uniform for $\eta$ in a fixed compact interval. The test is bounded by one, so weak convergence and a sufficiently small fixed $t$ imply \eqref{eq:separation}. No microscopic small-time limit is interchanged with $k\to\infty$. Appendix~\ref{app:averaging} supplies the occupation and inverse-clock passage.

The distinct limiting two-time laws remain distinguishable after any fixed finite independent Gaussian noise is added only to the two \emph{terminal testing} readings: Gaussian convolution is injective. This qualitative statement gives no useful quantitative power bound and does not relax the controller's microscopic precision requirement.

\section{Controller information and timing}\label{sec:erasure}
History-aware processing matters. Saha, Lucero, Ehrich, Sivak and Bechhoefer~\cite{saha2022} show that Bayesian filtering can remove an apparent noise cutoff of a simpler information-engine policy. Our obstruction therefore concerns the full admitted channel, not failure of one cosine rule.

\begin{theorem}[Capped circular-channel erasure]\label{thm:erasure}
Assume at most $N_k$ circular readings are the controller's only state-dependent inputs. Its initialization and policy seed are independent of the physical state and driving noise. Processing, sampling times and stopping depend only on previous readings, internal state and independent policy randomization. Controls obey the fixed amplitude and temperature bounds and are admissible. Let $w$ be the circular error density relative to angular Lebesgue measure, with fresh IID errors independent of the policy seed, initial state and driving noise, and let $\Ucirc$ be uniform circle measure. Then the joint testing record, which may include full exact $X$, readings, policy seed and controls, but not the sensor errors, satisfies
\begin{equation}\label{eq:erasure}
 \TV(P_0^w,P_k^w)\leq\frac{\sqrt{C/2}}k
       +\sqrt{2N_kD(w\Vert\Ucirc)}.
\end{equation}
For wrapped Gaussian variance $v>0$,
\begin{equation}\label{eq:noise}
 D(w_v\Vert\Ucirc)\leq\frac{2e^{-v}}{1-e^{-3v}}.
\end{equation}
Thus $N_k=O(k^2)$ and $v_k-2\log k\to\infty$ suffice for TV collapse.
\end{theorem}
\begin{proof}
With uniform errors the outputs can be generated as exogenous IID uniform symbols, independent of the initial state, driving noise and policy seed. Conditional on these symbols and the policy seed, control schedules are deterministic. Theorem~\ref{thm:opacity} therefore gives $D(P_0^{\Ucirc}\Vert P_k^{\Ucirc})\leq C/k^2$ on the joint scalar record.

Under each fixed microscopic hypothesis compare the full-state $w$- and uniform-channel experiments. Given state and past outputs, their between-read physical kernels coincide. The emission likelihood ratio is $2\pi w(\Psi_n-kX_{t_n})$, with conditional entropy $D(w\Vert\Ucirc)$. Pad unused slots with common dummy outputs. The chain rule, projection and Pinsker give $\TV(P_i^w,P_i^{\Ucirc})\leq\sqrt{N_kD(w\Vert\Ucirc)/2}$. A triangle inequality proves \eqref{eq:erasure}. This is sequential likelihood bookkeeping of the kind used by Kaufmann, Capp\'e and Garivier~\cite{kaufmann2016}; the emission comparison is made before projecting, not by freezing an endogenous schedule under the wrong measure.

Relative to uniform measure, the wrapped Gaussian density is $1+2\sum_{n\geq1}e^{-n^2v/2}\cos(n\psi)$. Relative entropy is at most its chi-square divergence, $2\sum_{n\geq1}e^{-n^2v}$. Since $n^2\geq1+3(n-1)$, geometric summation gives \eqref{eq:noise}.
\end{proof}

The controller cannot also receive unwrapped positions, exact-$X$ event triggers or a state-informed seed. Arbitrary filtering of its allowed circular history is included. A single unknown phase offset is not fresh uniform noise, and vanishing first harmonic alone does not erase all nonlinear responses. At bounded sampling rate, the specified fixed-noise success and sufficient growing-$v$ erasure leave an unresolved statistical window. Sections~\ref{sec:filtering}--\ref{sec:occupation-obstruction} show what memory and a growing rate change, and what remains open (Fig.~\ref{fig:information}).

\begin{figure*}[t]
\centering\includegraphics[width=\textwidth]{figure2_information.pdf}
\caption{Controller information and resources. The tester may receive the full scalar path, sensor outputs, seed and controls, but not the hidden sensor errors. At bounded deterministic operational-grid rate, every diverging Gaussian phase variance removes the oscillatory-force occupation; the full-record erasure theorem requires the stronger sufficient condition $v_k-2\log k\to\infty$. The intermediate full-record question remains open. The specified operational-linear construction instead pays rate $1024e^{v_k}$ and memory $\lceil16e^{v_k}\rceil$ to retain a scalar testing gap for arbitrary finite-per-$k$ noise. These are theorem regimes, not a sharp statistical phase diagram.}\label{fig:information}
\end{figure*}

\subsection{The clock is part of the protocol}
Sampling instead at fixed physical intervals changes the frozen-cell occupation law. For physical fast-time spacing $c$, let
\begin{equation*}
 h(s)=m+(h_0-m)e^{-\lambda s},\qquad
 J=\int_0^c h(s)^{-1}ds.
\end{equation*}
For every invariant skeleton law, its mean frozen-cell diffusion $D_c=\E(J/c)$ satisfies
\begin{equation}\label{eq:physical}
 \left|D_c-\frac1{\sqrt{1-\alpha^2}}\right|
 \leq\frac{2\alpha}{\lambda(1-\alpha)^2c}
 +\frac{2e^{-c/(1+\alpha)}}{(1-\alpha)(1-e^{-3c/(1+\alpha)})}.
\end{equation}
At $\alpha=3/10$, $\lambda=1$, $c=100$, this gives $D_{100}>12653/12250>1.03$. Appendix~\ref{app:physical} proves the estimate. This is a frozen-cell counterexample to transferring \eqref{eq:normalization} to a physical grid, not a full homogenization theorem for that changed experiment. Sampling-dependent occupation effects have experimental precedents in Fern\'andez-Rodr\'iguez et al.~\cite{fernandez2020}; they do not establish a hardware implementation of the present noise-only actuator.

\section{Information per phase-mixing time}\label{sec:filtering}
The full-record bound in Theorem~\ref{thm:erasure} charges information over the whole experiment. A different bound controls the phase-locked force per mixing time. This distinction allows a converse covering all sensor histories and a construction whose noise can grow jointly with $k$.

For this section, sampling is deterministic in fast operational time: $s_n=nc$, with rate $R=1/c$. The errors have law $Q$ on the circle, independent across readings and independent of the entire phase path and controller seed. Write $d=D(Q\Vert\Ucirc)$ in nats. The controller sees only circular readings, its own state and known time. A state-informed seed, unwrapped position input or exact-phase sampling trigger is excluded. The frozen phase has generator $\partial_\phi^2$, and stationary expectations include the uniform cell age.

\begin{theorem}[All-history rectification bound]\label{thm:filter-bound}
For any stationary causal output $h\in[1-\alpha,1+\alpha]$, with arbitrary sensor-history processing and $0<\alpha<1/2$,
\begin{equation}\label{eq:filter-bound}
 |\beta|=|\E[h\cos\Phi]|\leq\alpha\min\{1,\sqrt{Rd}\}.
\end{equation}
No finite-memory or actuator equation is required.
\end{theorem}
The proof balances Bayesian information increments against first-harmonic diffusion. If $z_n$ is the conditional mean of $e^{i\Phi_{nc}}$ after reading $n$, prediction multiplies it by $e^{-c}$. Conditional orthogonality and Pinsker give
\begin{equation*}
 \E|z_n|^2\leq e^{-2c}\E|z_{n-1}|^2+2d.
\end{equation*}
The stationary energy loss cancels the within-cell age integral, leaving conditional harmonic energy at most $d/c$. Cauchy--Schwarz proves \eqref{eq:filter-bound}. Appendix~\ref{app:filter-bound} gives the exact filtration and information calculation, including infinite pasts.

\subsection{A finite-memory construction}
For centered wrapped Gaussian phase errors with variance $v>0$, put $\rho=e^{-v/2}$ and define
\begin{equation}\label{eq:filter-design}
 c=\rho^2/1024,\qquad m=\lceil16/\rho^2\rceil,
\end{equation}
\begin{equation}\label{eq:filter-command}
 g_n=\operatorname{clip}_{[-1,1]}\!\left(
 \frac1{m\rho}\sum_{j=0}^{m-1}\cos\Psi_{n-j}\right),
 \qquad M_n=1+\alpha g_n.
\end{equation}
Hold $M_n$ over a cell and use the \emph{new} actuator
\begin{equation}\label{eq:filter-actuator}
 \frac{dh}{ds}=M_n-h,
 \qquad \frac{dh}{dt}=\frac{k^2}{h}(M_n-h).
\end{equation}
It is linear in operational time, whereas \eqref{eq:actuator} is linear in physical time. The distinction is part of the design, not an inherited identity. The construction assumes known $k$ and calibrated $\rho$; a known nonzero noise mean may be removed before forming the cosine.

\begin{theorem}[Sampling order for a fixed rectification target]\label{thm:filter-rate}
The stationary suspension of \eqref{eq:filter-design}--\eqref{eq:filter-actuator} satisfies
\begin{equation}\label{eq:filter-positive}
 \E h=1,\qquad \beta\geq\alpha/16.
\end{equation}
Every controller covered by Theorem~\ref{thm:filter-bound} with $\beta\geq\alpha/16$ requires
\begin{equation}\label{eq:filter-rates}
 \frac{1-e^{-3v}}{512}e^v\leq R,
 \qquad R_{\rm construction}=1024e^v.
\end{equation}
Thus the required rate has order $e^v$ as $v\to\infty$ for this frozen rectification objective; the constants are not optimal.
\end{theorem}
\begin{figure}[t]
\centering\includegraphics[width=\columnwidth]{figure4_rate_bounds.pdf}
\caption{Necessary and constructive fast sampling rates for the frozen target $\beta\geq\alpha/16$ under centered wrapped Gaussian noise. Both bounds have exponential order $e^v$ but leave a large constant gap. The shading separates the proved bounds; it is not a fitted optimum or a universal physical-identification threshold. Curves are evaluated directly from \eqref{eq:filter-rates}.}\label{fig:filter-rates}
\end{figure}

The unclipped estimator has mean-square error at most
\begin{equation*}
 \frac{1-\rho^2}{2m\rho^2}+\frac{(m-1)c}{2}
 \leq\frac5{128}
\end{equation*}
against the current phase cosine. Clipping preserves this bound. The boundary correlation is at least $1/4$, cell-age averaging retains at least half, and the rate-one actuator retains half again. A common phase shift by $\pi$ gives mean-zero command and exact unit clock normalization. The necessary rate follows from \eqref{eq:filter-bound} and \eqref{eq:noise}. Full details appear in Appendix~\ref{app:filter-construction}.

Information/flux bounds and filtering noisy feedback are established~\cite{cao2009,saha2022}. Kutschireiter, Rast and Drugowitsch~\cite[Section IV.B, Theorem 2]{kutschireiter2022} scale weak circular observation strength as the square root of the time step to maintain Fisher information per unit time. That is a close precursor to the inverse-squared-coherence principle. The exact all-history KL bound and its thermal realization are the narrower statements here; exponential sampling by itself is not a new general principle.

\section{A physical construction uniform in sensor noise}\label{sec:uniform-filter}
The memory dimension in \eqref{eq:filter-design} grows exponentially, so a fixed-parameter averaging argument does not justify joint limits. We obtain a uniform comparison without differentiating the estimator or solving a high-dimensional Poisson equation.

\begin{theorem}[Uniform noisy physical realization]\label{thm:uniform-filter}
Let $v_k>0$ be any sequence finite at each $k$. Use \eqref{eq:filter-design}--\eqref{eq:filter-actuator}, with zero-padded initial register and $h_0=1$, on the source pair with $a_t=0$. Let $\beta_k$ be its frozen coefficient. For every bounded Lipschitz $w$ and fixed operational horizon $U$,
\begin{equation}\label{eq:uniform-occupation}
\begin{aligned}
 \E\sup_{t\leq U}\left|\int_0^t w(Z_u)(h_u-1)du\right|&=O(k^{-1/2}),\\
 \E\sup_{t\leq U}\left|\int_0^t w(Z_u)
 (h_u\cos(kX_u)-\beta_k)du\right|&=O(k^{-1/2}).
\end{aligned}
\end{equation}
Constants are independent of $v_k,c_k,m_k$. Along each subsequence with $\beta_k\to\beta_*$, the alternative physical paths converge weakly on compact horizons to $L_{\beta_*}$ in \eqref{eq:effective}; reference paths converge to $L_0$. Every such $\beta_*$ lies in $[\alpha/16,\alpha]$. One common sufficiently small $t>0$ gives
\begin{equation}\label{eq:uniform-test}
 \liminf_{k\to\infty}\TV(P_k^X,P_0^X)
 \geq\frac{\varepsilon\alpha c_Wt^2}{128}>0
\end{equation}
for the two-time scalar laws at $0,t$.
\end{theorem}
If $\beta_k$ does not converge, a single alternative limit law is not asserted. Equation~\eqref{eq:uniform-test} uses a bounded continuous witness and does not claim microscopic path-TV convergence to an effective diffusion or a finite-$k$ onset.

The proof has two uniform bounds. First, the elapsed register horizon satisfies $mc<17/1024$. Over sensor-aligned fast blocks of length $\lceil1/c\rceil c$, circle Brownian motion has a uniform minorization. Phase coupling followed by shared future marks flushes the register in bounded time, after which $h$ contracts at rate one. The integrated discrepancy of each relevant reward from a stationary comparison is at most $24$, independently of register dimension.

Second, conditional on a slow block's full starting state, remove only the visible drift by Girsanov. Since $|hF_x|\leq B=5(1+\alpha)$, the full-block relative entropy is at most $B^2\delta/4$. Its effect on a bounded block reward is independent of the number of readings in that block. The proof conditions on independent future error marks, normalizes the likelihood conditionally, then integrates their unchanged law back; it never grants those marks to the controller. Blocks of slow length $\delta=\lceil k/c\rceil c/k^2\in[1/k,2/k]$ give \eqref{eq:uniform-occupation} by conditional means, martingale differences and slow-weight increments. Appendix~\ref{app:uniform-filter} supplies the constants, Brownian segment coupling and inverse-clock passage. These are applications of standard Girsanov and averaging methods~\cite{lalley2016,liu2020}.

\subsection{Paid sampling, memory and variation}
With $V_k=\nu_k|M-h|$, stationary integration of $h\cos\Phi$ gives $\beta_k=\nu_k[(M-h)\cos\Phi]$, hence
\begin{equation*}
 \alpha/16\leq V_k\leq2\alpha.
\end{equation*}
The same occupation argument controls $|M-h|$. For every fixed physical $T>0$,
\begin{equation}\label{eq:uniform-costs}
 \frac{N_T}{k^2e^{v_k}}\xrightarrow{\mathsf P}1024T,
 \quad \frac{\Var_{[0,T]}h}{k^2}-TV_k\xrightarrow{\mathsf P}0.
\end{equation}
Here $N_T=1+\lfloor k^2u(T)/c_k\rfloor$, and memory is $\lceil16e^{v_k}\rceil$ real-valued readings. Variation is $\Theta(k^2)$ in probability, not an almost-sure eventual lower bound. Physical derivative is bounded by $2\alpha k^2/(1-\alpha)$. For each finite $k$, the controller uses finitely many observations on compact horizons and finitely many stored real-valued variables, but there is no uniform hardware, precision, processing or energy budget.

\section{What insufficient information rate removes}\label{sec:occupation-obstruction}
The stationary bound has a finite-$k$ counterpart without finite-memory or stationary-initialization assumptions. It controls the oscillatory force, rather than comparing entire experiments.

\begin{theorem}[Finite-scale occupation obstruction]\label{thm:occupation-obstruction}
Consider $dZ_u=h_uF^k(Z_u)du+\sqrt2\,dB_u$ with $|F^k|\leq M_0$, $0<a\leq h\leq b$. The only state information driving $h$ is independent-error circular readings on a deterministic fast operational grid of rate $R_k$, together with an independent seed. Put $d_k=D(Q_k\Vert\Ucirc)$ and $e_k=\min(2d_k,1)$. If $R_ke_k\to0$, then for bounded Lipschitz $w$ and fixed $U$,
\begin{equation}\label{eq:occupation-obstruction}
 \E\sup_{t\leq U}\left|\int_0^t h_u w(Z_u)
       \cos(kX_u)du\right|\longrightarrow0.
\end{equation}
More generally the weight may be bounded, progressively measurable for the full physical filtration, with uniform first-moment increments bounded by $C(\sqrt{u-t}+u-t)$.
\end{theorem}
Conditioning at a block start may reveal the initial phase, but costs at most one unit of posterior harmonic energy. Between readings, bounded drift gives $(|z|^2)'\leq-|z|^2+B^2/k^2$ with $B=bM_0$. Each reading adds at most $e_k$ in mean energy. Conditional Cauchy--Schwarz and a block martingale argument prove the theorem; Appendix~\ref{app:occupation-obstruction} gives an explicit bound. Adaptedness of the weight is necessary for that argument.

For bounded $R_k$ and centered wrapped Gaussian $v_k\to\infty$, the source's integrated perturbing drift is $O(e^{-v_k/2}+k^{-1/2})$ uniformly on a fixed physical horizon. Random inverse clocks are allowed because the operational estimate is uniform in time. This does not determine the mean of an arbitrary controller, couple its two hypothesis-dependent laws, or remove information in sensors, controls and fluctuations.

The first three statements below concern deterministic operational-grid sampling, not all adaptive policies with a bounded average rate:
\begin{enumerate}
\item Bounded fast rate and any $v_k\to\infty$ erase the first-harmonic coefficient and oscillatory-force occupation.
\item If also $v_k-2\log k\to\infty$, Theorem~\ref{thm:erasure} erases the full admitted record.
\item In the intervening growing-noise regime, full-record distinguishability remains open.
\item At $R_k=1024e^{v_k}$ with the specified memory and actuator, Theorem~\ref{thm:uniform-filter} preserves a physical scalar testing gap for every finite-per-$k$ noise sequence.
\end{enumerate}
There is no contradiction: the positive construction does not have vanishing information per mixing time or total channel information. The sharp-order frozen target must not be promoted to a universal statistical threshold.

\section{Exact identification under stronger data}\label{sec:exact}
The finite-resource obstruction does not contradict a qualitative uniqueness theorem. Here every finite force amplitude is admitted, rather than fixing $U$, and exact output laws are known for all finite schedules and all finite sample vectors.

\begin{theorem}[Conditional thermal rigidity]\label{thm:rigidity}
For $i=1,2$, consider \eqref{eq:model} on $\R^{n_i}$ with bounded globally Lipschitz real-analytic drift $F_i$ and positive smooth reference stationary density $p_i$. Suppose:
\begin{enumerate}
\item For some $\gamma_i>0$, $\int p_i(z)^2e^{\gamma_i\sqrt{1+|z|^2}}dz<\infty$.
\item A common deterministic reset control sends $p_i$ to a point in the long-time limit. The complete analytic controlled realizations based there are globally observable and weakly reachable in the control-group sense.
\item Positive-time finite-word reachable states are dense. On a dense open set there are full-rank local charts, each made from finitely many scalar samples along a single future control word. The word may depend on the prepared state.
\item From their reference preparations, all scalar finite-dimensional laws agree for every finite force/temperature word, with arbitrary finite force values and segment temperatures in an open interval $I\subset(0,\infty)$.
\end{enumerate}
Then $n_1=n_2$ and the systems are conjugate by $\Phi(z)=Oz+d$, with $O$ orthogonal, $Oe_1=e_1$ and $d_1=0$. Their reference diffusion EPRs agree, including as extended integrals.
\end{theorem}
The deterministic diffeomorphic-realization step is imported from Jakubczyk~\cite{jakubczyk1980}, who explicitly cites Sussmann's minimal-realization antecedent~\cite{sussmann1976}. The inspected short article states the theorem; its fuller journal proof~\cite{jakubczyk1980full} was not accessible in this review. Parameter holomorphy uses the common-domain operator framework of Kato~\cite{kato1995} and Vogt and Voigt~\cite{vogtVoigt2018}. These imports do not themselves identify the thermal metric from a noninvertible scalar observation.

Wang, Wang, Li, Gong and Zhang~\cite{wang2026} recover latent diffusion geometry under a square diffeomorphic observation map and two diagonal diffusion regimes with distinct coordinate variance ratios. Their setting differs from a scalar temporal observation and proportional common-temperature changes, but the diffusion-metric mechanism is directly adjacent and deserves explicit credit. Veeravalli and Raginsky~\cite{veeravalli2025} treat strong stochastic realization from a semimartingale input, whereas the data here are weak controlled scalar output laws without observed driving noise.

Appendix~\ref{app:rigidity} verifies the weighted generator, the cold/reset order and the single-future covariance argument. The family in Section~\ref{sec:family} meets the qualitative hypotheses at each finite $k$. Its observability proof uses arbitrarily strong but finite translation pulses, which are outside a statistical experiment with fixed $U$. Even without that distinction, \eqref{eq:curvature} already proves passive exact separation for each finite member. No stable inversion, finite-data reconstruction, or arbitrary unbounded-confinement extension follows from Theorem~\ref{thm:rigidity}.

\section{Interpretation and limitations}
The results distinguish exact identification, testing a known pair and uniformly estimating an unknown reference EPR. The example leaves spatial derivatives uncontrolled while keeping drift magnitude, preparation and a reference mixing bound fixed. Positive consistency results under compactness and uniform regularity, such as Ekren and Nadtochiy~\cite{ekren2025}, are therefore compatible with it. Entropy information lost by decimation or homogenization is established in Bo and Celani~\cite{boCelani2017} and Lim~\cite{lim2021}. The present negative result is a finite-$k$ observed-path KL comparison, not merely a comparison of weak effective trajectories.

The memoryless fixed-noise protocol requires a known spatial scale, order-$1/k$ raw position resolution, a precise internal clock and order-$k^2$ response. The filtered protocol trades growing noise for exponential sampling and memory, while keeping physical response of order $k^2$. Its mathematical finite-per-$k$ construction does not establish uniform hardware or processing feasibility. In both cases $\beta$ is neither the reference EPR nor controlled-process dissipation. Sample count and actuator variation are resources, not work or heat. Ehrich, Still and Sivak~\cite{ehrich2023} give explicit energetic accounting for feedback controllers; no such accounting is provided here.

The physical interpretation also depends on the stated It\^o noise-only actuator. Breoni, Blossey and L\"owen~\cite{breoni2022} study related phase-sensitive noise transport under a different convention. Colored-noise and delay limits can introduce additional drift, as in Hottovy, McDaniel and Wehr~\cite{hottovy2019}; their fixed-regularity results cannot silently be made uniform in the growing derivatives of this family. Unknown $k$, correlated sensor errors, raw unwrapped filtering, clock uncertainty and realistic actuator dynamics remain separate problems.

The frozen rectification target has a matched exponential sampling order, but this is not an optimal transition for all physical tests. Vanishing oscillatory-force occupation leaves a bounded-rate full-record problem unresolved. No useful finite-$k$ onset is obtained from the small-time scalar witness. The inherited linear cloak/quench calculation, compact rigidity route, hidden-angle countercontrol and temporal alias remain in the preserved companion lineage. They delimit or motivate the present result rather than add independent headline claims. Older nonstationary realization work by Badawi, Lindquist and Pavon~\cite{badawi1979} and Baram~\cite{baram1981} requires further full-text comparison. No absence-of-prior-theorem claim is made.

\section{Formal verification scope}\label{sec:formal}
The inherited Lean record contains 29 compiled declarations in four scientific files: 10 conditional moment bounds, six finite Fourier results, five numerical order checks and eight finite-model results. They include a four-atom nonvacuity witness with $\beta=2/15$ and a variation quantity $13/120$ for the earlier continuous-command algebra. Reported dependencies are the standard axioms \texttt{Classical.choice}, \texttt{Quot.sound} and \texttt{propext}, with no \texttt{sorryAx} or custom axiom. These are retained build receipts, not a new compilation claim by this manuscript pass.

The original positive functionals act on \emph{all} real-valued functions. Such a real-valued positive functional cannot extend diffuse expectation even on a compact state space: a pointwise-finite nonintegrable function dominates bounded truncations whose expectations diverge. The finite witness is valid; it does not instantiate the physical continuous invariant law. In particular, the 29 declarations do not prove Theorems~\ref{thm:opacity}, \ref{thm:positive}, \ref{thm:erasure} or \ref{thm:rigidity}, stochastic averaging, or membership of a physical response in the stored narrow continuum interval. The held noisy command also has different stationary identities from the old exact command.

A subsequent bounded-scope fallback compiled ten finite-only modules with Lean 4.35.0, with ten standard-only principal axiom audits and a clean reimport. It proves finite-sum probability-vector bindings, the inherited conditional \mbox{bounds} and selected deterministic response and clock arithmetic. Three expected-rejection controls passed. Appendix~\ref{app:formal} states the accepted scope; it does not turn conditional algebra into a theorem about a continuous stochastic law.

\newpage 
Two subsequent independent Mathlib modules add 32 and 10 public deterministic theorems for the present extension. Their separate cold builds used Lean 4.35.0-rc4 and standard axioms only. They verify harmonic-energy recursion algebra, clipping, ceiling-window and rate arithmetic, scalar coupling costs, endpoint counts and conditional clock/testing implications. They do not instantiate conditional probability, Brownian motion, Girsanov, the witness integral or limiting laws. The later module is not a joined rebuild of the earlier one; neither is a repair of the diffuse-expectation boundary above. Thus Theorems~\ref{thm:filter-bound}--\ref{thm:occupation-obstruction} retain analytic proofs. Exact source hashes, scope notes and compiler receipts are in the private companion.

The continuous invariant-law, information, stochastic-limit and statistical-distance arguments remain outside accepted kernel verification. This is a statement of present coverage, not a pending claim that must be filled by a module count.

\clearpage\onecolumn
\section{Research method and contributions}
Mark Gladden conceived and directed AbPh at EQP AI, engineered its prototype orchestration and catalyst-driven workflow, developed controls, and supervised criticism, repair, formalization and manuscript preparation. Narrative catalysts supplied semantic prompts for hypothesis generation, not proof evidence. This candidate does not establish the effectiveness of that research method.

OpenAI models contributed substantively to ideation, derivations, proof drafts, code, literature comparison, criticism, formalization and writing. Internal AI criticism and computational checks are not human peer review. The analytic arguments outside the stated formal scope have not been independently validated by an external mathematical referee. Attribution identifies prior results and methods; it implies neither participation nor endorsement by the cited researchers.

\section*{Availability}
The private review package contains editable \LaTeX, the rendered paper, plotting code, retained figure values, a claim-to-source map, bibliography, build diagnostics and a self-critic. The filtering extension is retained as an additive unimported research revision with independently reviewed analytical checkpoints and separate scoped formal receipts. The unchanged cumulative native source preserves earlier branches and failed certificates. Literature PDFs were acquired for private comparison and are not redistributed with this manuscript. No public deposition or public reproducibility release is asserted.

\appendix
\renewcommand{\theequation}{\thesection\arabic{equation}}
\counterwithin*{equation}{section}
\section{Reference family and deterministic realization properties}\label{app:family}
The product coordinates $r=x+y$ and $s=x-y$ have Jacobian $dx\,dy=dr\,ds/2$. Integrating $\sech^2r/2$ and $\sech s/\pi$ gives the normalization in \eqref{eq:family}. A direct marginal integral is
\begin{equation}
 \int_\R\sech^2(x+y)\sech(x-y)\,dx=\frac\pi2\sech^2y.
\end{equation}
For example, put $a=e^{-2y}$ and $t=e^{x+y}$. The integral becomes $8a\int_0^\infty t^2[(1+t^2)^2(1+a^2t^2)]^{-1}dt=2\pi a/(1+a)^2$. Thus $\tanh Y$ is uniform on $(-1,1)$ and $\E_pq^2=1/3$. Reflection gives the same $x$ marginal. The density has all polynomial moments and satisfies the exponential $L^2$ condition in Theorem~\ref{thm:rigidity}.

For completeness, the conservative mixing bound uses one-dimensional density comparison with symmetric Laplace distributions. The rate-$\ell$ Laplace law has Poincar\'e constant at most $4/\ell^2$. The $r$ law lies between $1/2$ and $2$ times the rate-two Laplace density; the $s$ law lies between $2/\pi$ and $4/\pi$ times the rate-one density. Their Poincar\'e constants are therefore at most four and eight. Tensorization and $|\nabla_zv|^2=2(|\partial_rv|^2+|\partial_sv|^2)$ give $\Var_pv\leq4\int|\nabla_zv|^2p$. Since $\nabla\cdot(pb_k)=0$,
\begin{equation}
 \frac d{dt}\|P_t^kv\|_2^2=-2\|\nabla P_t^kv\|_2^2\leq-\frac12\|P_t^kv\|_2^2.
\end{equation}
Ellipticity, irreducibility and the invariant probability density give uniqueness of the reference law. The contraction concerns this reference law, not every controlled temperature.

Write $A=\tanh r$, $D=\tanh s$. Then $|\nabla V|^2=8A^2+2D^2$ and $\max(|\tanh x|,|\tanh y|)\leq\sqrt{A^2+D^2}$. Decompose $b_k$ into $\varepsilon(q'\sin(kx)/k,-q\cos(kx))$ and $\varepsilon q\sin(kx)(-V_y,V_x)/k$. Using $|\sin(kx)|/k\leq\min(|x|,1)\leq2|\tanh x|$ gives the global, non-strict bound
\begin{equation}
 |b_k|\leq\varepsilon\bigl(\sqrt{5/2}+1\bigr)|\nabla V|
 \leq3\varepsilon|\nabla V|.
\end{equation}
Both sides vanish at the reset. Consequently the zero-force deterministic flow satisfies
\begin{equation}
 \dot V\leq-(1-3\varepsilon)|\nabla V|^2.
\end{equation}
The function $V$ is proper with a unique critical point at zero, so all trajectories converge to the common reset.

At $x=0$, $F_{k,x}(0,y)=-\tanh y$. If two states with the same observed $x$ have identical outputs for every force word, apply progressively shorter, stronger finite pulses translating $x$ to zero. Bounded drift makes the hidden displacement vanish in that limit. Subsequent zero-force output derivatives identify $y$. This is global deterministic observability, and it uses no common force cap.

For fixed $y$, $x\mapsto F_{k,y}(x,y)$ is analytic and nonconstant: its base values at opposite infinities differ by two, while the perturbation is at most $0.4$. At every point some $x$ derivative is nonzero. Iterated brackets of $\partial_x$ and $F_k$ therefore span both directions. Complete controlled fields and connectedness give weak reachability. Dense positive preparation follows by prescribing $x$ through a precomputed scalar input: far negative and positive $x$ give opposite uniformly nonzero hidden drifts on any bounded $y$ range. Fast finite translations, holds and a final translation approach any target state. Finite constant words approximate the resulting finite smooth control. This is open-loop preparation, not hidden-coordinate feedback.

For any fixed $\delta>0$, one zero-force future defines $H_\delta(z)=(x,x(\Phi_\delta^kz))$. At reset,
\begin{equation}
 DF_k(0)=\begin{pmatrix}-3+\varepsilon&-1\\-1&-3-\varepsilon\end{pmatrix},\qquad
 \det DH_\delta(0)=-e^{-3\delta}\frac{\sinh(\sqrt{1+\varepsilon^2}\,\delta)}{\sqrt{1+\varepsilon^2}}\ne0.
\end{equation}
The determinant is independent of $k$ at that point. Analyticity makes its nonzero set dense and open. This does not give a uniform inverse chart on a fixed neighborhood or throughout stationary support: the higher derivatives grow with $k$.

\section{From exact scalar laws to a thermal isometry}\label{app:rigidity}
We give the analytic and metric bridges in Theorem~\ref{thm:rigidity}. Deterministic realization uniqueness remains an imported theorem with the completeness, observability and weak-reachability hypotheses specified in the main text.

\subsection{Temperature holomorphy for actual transition operators}
For one model choose $w(z)=e^{-\gamma\sqrt{1+|z|^2}}$ and $H_w=L^2(w\,dz)$, with the $\gamma$ in the theorem. Constants and bounded output characteristic functions lie in $H_w$. The initial-density functional is bounded because $p/w\in H_w$. Let $\ell=\log w$ and $Uv=w^{1/2}v$. For a fixed finite force $a$ and $F_a=F+e_1a$, conjugation gives
\begin{equation}\label{eq:weighted}
 U(\theta\Delta+F_a\cdot\nabla)U^{-1}
 =\theta\Delta+(F_a-\theta\nabla\ell)\cdot\nabla
 +\theta\left(\frac{|\nabla\ell|^2}{4}-\frac{\Delta\ell}{2}\right)
 -\frac{F_a\cdot\nabla\ell}{2}.
\end{equation}
All lower-order coefficients are bounded, locally uniformly for complex $\theta$ near each positive real value. The estimate $\|\nabla v\|_2\leq\eta\|\Delta v\|_2+C_\eta\|v\|_2$ makes the perturbation relatively Laplacian-bounded with relative bound zero. The closed realization has common domain $H^2(\R^n)$, is locally sectorial after shifting, and depends affinely on $\theta$. Parameter-semigroup holomorphy follows from the common-domain or form-family results of Kato~\cite{kato1995} and Vogt--Voigt~\cite{vogtVoigt2018}.

This analytic semigroup is the Markov transition semigroup, not an unrelated PDE object. Bounded Lipschitz drift gives a unique nonexplosive diffusion. Gaussian transition-kernel bounds, together with $w(x)/w(y)\leq e^{\gamma|x-y|}$, give bounded strongly continuous transition operators on $H_w$. It\^o's formula identifies the generator on $C_c^\infty$. This is an operator core for the conjugated $H^2$ realization, by approximation. Inclusion of the closed realization in the Markov generator is equality: at a common sufficiently large resolvent parameter, surjectivity of the former and injectivity of the latter resolvent equation force the domains to coincide.

A scalar cylinder characteristic function is a pairing of $p/w$ with a finite product of these semigroups and bounded multiplication operators, ending in $1$. It is jointly real analytic in the positive segment temperatures. Equality on $I^m$ extends one variable at a time to all positive temperatures. Analyticity in elapsed time alone would not suffice for this step.

\subsection{Cold preparation before infinite reset}
Take the selected temperatures to zero while all segment durations remain fixed. Additive-noise convergence and the Lipschitz drift estimate give convergence to the corresponding mixed hot/cold experiment. Compact initial sets suffice, with tightness and bounded tests extending the result to $p$. Only after this step send the cold reset duration to infinity. This produces equal deterministic input-output maps based at the two reset states. Taking an infinite \emph{positive}-temperature reset first would not produce the required point mass.

The complete analytic minimal-realization theorem gives a global diffeomorphism $\Phi$ carrying controlled vector fields, reset and output into one another, and equal dimensions. Where group-duration data are needed, analyticity in the real duration variables extends equality from positive words. Completeness is essential here; generic unbounded forward-confining drift is not a replacement hypothesis. Dense positive preparation is a distinct assumption used next.

\subsection{One shared future chart measures the metric}
Prepare a positive-word reachable state $z$ and its conjugate $\Phi(z)$ in the cold limit. Insert a hot segment of temperature $\theta_*>0$ and duration $\delta$, then follow one cold future word with scalar sample vector $H$. All its entries are observations after the \emph{same} hot kick. Local bounded smooth truncations of the sample values preserve its differential and remove irrelevant global moment requirements. The short-kick covariance is
\begin{equation}\label{eq:kick}
 \Cov(H(Z_\delta))=2\theta_*\delta\,DH(z)DH(z)^{\mathrm T}+o(\delta).
\end{equation}
Deterministic conjugacy gives $H_2\circ\Phi=H_1$. Equality of the measured joint laws, together with \eqref{eq:kick}, implies
\begin{equation}
 DH_2\,D\Phi D\Phi^{\mathrm T}DH_2^{\mathrm T}=DH_2DH_2^{\mathrm T}.
\end{equation}
On the full-rank chart domain, left-inverse cancellation yields $D\Phi D\Phi^{\mathrm T}=I$. Dense positive preparation and continuity extend this identity everywhere. A global Euclidean local isometry is a rigid motion. Preservation of the observation $z_1$ and force port $e_1$ gives $Oe_1=e_1$ and $d_1=0$. It carries the reference invariant law, current and Euclidean noise metric to those of the other model, preserving \eqref{eq:epr}.

No incompatible counterfactual futures are combined into a covariance matrix. Neither the unobserved kick nor a negative-time flow is granted as an actual sensor or actuator. Analytic continuation is an exact-law inference step and may be arbitrarily unstable. Two calibrated positive temperature levels can replace $I$ if every arbitrarily fast finite switching word is known exactly: deterministic alternation approximates each intermediate integrated covariance. This idealization still requires unbounded switching resolution and does not yield a finite two-experiment estimator.

\section{Response arithmetic and the within-cell reward}\label{app:response}
For the stationary first-order filter $U'=\lambda(C-U)$, solving its boundary recurrence gives
\begin{equation}
 R=\frac{\rho e^{-c}(1-e^{-\lambda c})}{2(1-e^{-(1+\lambda)c})}.
\end{equation}
The age-$r$ correlation is
\begin{equation}
 A(r)=e^{-(1+\lambda)r}R+(1-e^{-\lambda r})e^{-r}\rho/2.
\end{equation}
Direct integration yields $c^{-1}\int_0^cA(r)dr=\rho\lambda(1-e^{-c})/[2(1+\lambda)c]$. Figure~\ref{fig:age} compares this value with the boundary correlation. The two are different observables. Replacing the true phase during a hold by its boundary value changes the response calculation.

At $\alpha=1/10$, $\lambda=c=1$ and $v=1$, the series remainder is $1/240$, and
\begin{equation}
 \beta\geq\frac{e^{-1/2}(1-e^{-1})}{40}-\frac1{240}>\frac{29}{6000}.
\end{equation}
The strict rational bound uses $e^{-1/2}>3/5$ and $1-e^{-1}>3/5$. Indeed the exponential series gives $5/2<e\leq87/32<25/9$. This is analytic arithmetic, not a fitted confidence interval. A computed sufficient interval that crosses zero would be an inconclusive certificate, not proof of zero or negative response.

For the scalar witness let $Q=q(y)\partial_y$, $L_\eta=L_0-\eta Q$ and $g=\tanh x$. Since $Qg=0$,
\begin{equation}
 (L_\eta^2-L_0^2)g=-\eta q(\partial_yf_x)g',\qquad
 \E_p[gg'q\partial_yf_x]=\frac{5\pi}{2}-\frac{116}{15}>0.
\end{equation}
To evaluate the integral, condition on $X=x$ and put $z=\tanh(x/2)$. Direct rational integration with $t=e^y$ gives
\begin{equation}
 A(x):=\E_p[q(Y)\partial_yf_x(x,Y)\mid X=x]
 =\frac{z(14+3z^2-z^6)}{8(1+z^2)}.
\end{equation}
Combining this with $p_X(x)=\sech^2x/2$ reduces the constant to
\begin{equation}
 c_W=\int_{-1}^1\frac{z^2(14+3z^2-z^6)(1-z^2)^3}{4(1+z^2)^6}\,dz
 =\frac{5\pi}{2}-\frac{116}{15}.
\end{equation}
The integrand is nonnegative and not identically zero, so positivity does not depend on rounded decimal arithmetic. Bounded smooth effective coefficients justify a semigroup expansion. A Duhamel difference estimate gives a remainder $O(|\eta|t^3)$ uniformly on compact $\eta$ ranges, rather than two unrelated $O(t^3)$ errors. The bounded test expectation is therefore separated by at least $|\eta|c_Wt^2/4$ for sufficiently small fixed $t$. The convention $|\E_Pf-\E_Qf|\leq2\TV(P,Q)$ for $|f|\leq1$ gives \eqref{eq:separation}.

If fixed finite independent Gaussian noise is added to the two testing coordinates, convolution multiplies their characteristic functions by an everywhere nonzero Gaussian factor. Distinct limiting joint laws remain distinct. Weak convergence then supplies some bounded continuous separating test. This need not be the same tanh-product statistic and need not retain a practically useful gap.
\begin{figure}[tb]
\centering\includegraphics[width=0.72\textwidth]{figure3_age.pdf}
\caption{For $\lambda=1$ and $\rho=e^{-1/2}$, the first-order response coefficient averaged through the cell differs from the boundary correlation. These are deterministic formulas, not simulated nonlinear $\beta$ values. At $c=1$ their values are about $0.09585$ and $0.08156$, respectively; multiplication by $\alpha$ and the cubic remainder are still required to bound the physical response.}\label{fig:age}
\end{figure}

\section{Averaging with a sampled operational clock}\label{app:averaging}
This appendix explains why a stationary cell calculation can be used for the actual controlled microscopic process. It does not infer strong path-law convergence from weak diffusion convergence.

Let $P$ be the frozen skeleton kernel from \eqref{eq:cell} on the compact phase/temperature state space. Its actuator contraction factor is $\kappa=e^{-\lambda(1-\alpha)c}<1$. For nearby starting phases, the shifted circle heat kernels differ in TV by at most a constant times their circular distance. Use a common fresh mark and a maximal coupling of phase endpoints. The first-step actuator discrepancy is Lipschitz in the starting coordinates; it does not depend on the intervening Brownian bridge. If the endpoints meet, common subsequent increments and marks make actuator discrepancies contract. If the first attempt fails, its probability is of order the starting distance; subsequent attempts have a uniform positive success probability. Thus, for a compact-state metric $d$ and some $r_*<1$,
\begin{equation}\label{eq:couple}
 \E d(S_n,S'_n)\leq C(n+1)r_*^{n-1}d(S_0,S'_0).
\end{equation}
An arbitrary-start version gives convergence to the unique invariant skeleton. For centered Lipschitz reward $R$, the series $v=\sum_{n\geq0}P^nR$ converges in both sup and Lipschitz norms and solves $v-Pv=R$. No density or smoothing in the degenerate actuator direction is required.

For the actual microscopic process, the temperature trajectory inside a cell is exactly the frozen recursion: the held command was selected at its start. The operational visible drift is bounded uniformly in $k$, so its phase endpoint differs from the frozen Brownian endpoint by at most $C/k$. Conditional on the full microscopic past $\mathcal F_n$ (used only for proof estimates, not as controller information),
\begin{equation}\label{eq:kernelcompare}
 \bigl|\E[v(S_{n+1})\mid\mathcal F_n]-Pv(S_n)\bigr|\leq C\operatorname{Lip}(v)/k.
\end{equation}
The actual fast sequence need not be Markov. This estimate uses bounded drift amplitude and never differentiates the oscillatory $b_k$.

Multiply the Poisson decomposition by a bounded Lipschitz slow weight and by $c/k^2$, then sum over $O(k^2)$ cells. Boundary terms are $O(k^{-2})$; slow-weight summation by parts is $O(k^{-1})$ in $L^1$ because expected slow increments are $O(k^{-1})$; martingale suprema are $O(k^{-1})$ in $L^2$; and the accumulated conditional-kernel error from \eqref{eq:kernelcompare} is $O(k^{-1})$. The relevant rewards are integrated over each cell, not read only at its boundary. For example the frozen conditional reward for $h\cos\phi$ is
\begin{equation}
 \frac1c\E_E\int_0^c h(r;\theta,m)e^{-r}\cos\phi\,dr.
\end{equation}
It is Lipschitz in the starting state, as are the cell rewards for $h$ and $\lambda h|m-h|$. Centering the random cell rewards gives another martingale with scaled variance $O(k^{-2})$. Slow-weight freezing and within-cell phase drift cost $O(k^{-1})$ in total, and the incomplete terminal cell costs $O(k^{-2})$. Approximation and tightness extend the required occupation statements to bounded continuous slow weights.

These estimates, uniformly over upper endpoints, imply $t^k(u)=\int_0^uh_sds\to u$ uniformly in probability on compact intervals. Since $1-\alpha\leq h\leq1+\alpha$, inverse clocks also converge uniformly. Operational diffusion is already $\sqrt2 I$. The averaged drift is $f$ for the comparator and $f-\varepsilon\beta q\,e_y$ for the alternative, with uniformly $O(k^{-1})$ subleading drift. Bounded amplitudes and fourth-moment increment estimates give tightness. Compact smooth test martingales are uniformly bounded on each finite horizon; the occupation estimates pass their identities to the limit. The effective Lipschitz coefficients give weak uniqueness, identifying the full sequence and then its physical-time reparametrization.

For the costs, $N_T=1+\lfloor k^2u(T)/c\rfloor$ up to the one-read endpoint convention. Also $\Var(h)/k^2=\lambda\int_0^T|m-h|dt$. Averaging gives the limits in \eqref{eq:costs}. Stationarity of the continuous-through-refresh test $h\cos\phi$ gives
\begin{equation}
 \beta=\lambda\nu[h(m-h)\cos\phi]=\lambda\mu[(m-h)\cos\phi],
 \quad v_{\rm act}=\lambda\mu|m-h|.
\end{equation}
Thus $|\beta|\leq v_{\rm act}\leq2\alpha\lambda$. Deterministic bounds on both scaled costs upgrade convergence in probability to every finite $L^p$, not an almost-sure eventual order statement along all $k$.

\section{The fixed physical sampling counterexample}\label{app:physical}
Put $a=1-\alpha$, $b=1+\alpha$ in this appendix only. A fixed physical fast-time cell has $h(s)=m+(h_0-m)e^{-\lambda s}$ and
\begin{equation}
 J=\frac1{\lambda m}\log\left[1+\frac m{h_0}(e^{\lambda c}-1)\right],\qquad c/b\leq J\leq c/a.
\end{equation}
Its frozen phase endpoint is $\phi+\sqrt{2J}G$ modulo $2\pi$, conditional on start and mark. A stationary skeleton exists by compactness and Feller continuity; uniqueness is unnecessary. Since $|h(s)-m|\leq2\alpha e^{-\lambda s}$,
\begin{equation}
 |J/c-1/m|\leq2\alpha/(\lambda a^2c).
\end{equation}
Every one-cell wrapped heat density relative to uniform lies within
\begin{equation}
 R_c=2\sum_{n\geq1}e^{-n^2c/b}\leq\frac{2e^{-c/b}}{1-e^{-3c/b}}
\end{equation}
of one. The same bound therefore holds for the stationary sampled-phase marginal. For $G(\phi)=\E_E[1/(1+\alpha\cos(\phi+E))]$, uniform integration gives $\Ucirc G=(1-\alpha^2)^{-1/2}$, independently of the mark distribution, and $0<G\leq1/a$. Combining these estimates proves \eqref{eq:physical} for every invariant skeleton law.

At $\alpha=3/10$, $\lambda=1$, $c=100$, use $10/\sqrt{91}>131/125$, $2\alpha/(\lambda a^2c)=3/245$ and $R_c<1/500$. The last follows already from $c/b>10$ and $e>2$. Hence
\begin{equation}
 D_{100}>\frac{131}{125}-\frac3{245}-\frac1{350}
 =\frac{12653}{12250}>\frac{103}{100}.
\end{equation}
This finite fixed-$c$ result disproves exact unit mean diffusion for the physical-grid cell. It does not introduce an unproved joint $c,k$ limit or establish the full microscopic limit under the changed clock.

\section{The finite formal result and its boundary}\label{app:formal}
The inherited all-functions interface cannot represent the physical continuous expectation. For a law with uniform phase marginal, define $F(\phi)=\operatorname{dist}(\phi,0)^{-2}$ off zero and $F(0)=0$. This is finite at every point, Borel measurable, and has infinite integral. A positive real-valued functional on all functions agreeing with bounded expectations would satisfy
\begin{equation}
 L(F)\geq L(F\wedge n)=\int(F\wedge n)\,d\nu\longrightarrow\infty,
\end{equation}
contradicting $L(F)\in\R$. Compactness of the state space does not fix the domain problem. A bounded Borel algebra or a suitable integrable domain is needed.

The new finite fallback restricts the interface to finite state spaces. Ten modules compiled with Lean 4.35.0; ten principal declaration audits report standard axioms only, and a clean reimport passed. Nonnegative normalized finite probability vectors define finite-sum expectations with proved positivity and mass one. Exact bindings reproduce the four-atom physical and operational weights, clock relation, $\beta=2/15$, and the earlier variation quantity $13/120$. These old continuous-command quantities must not be substituted for the sampled-command identities in Section~\ref{sec:positive}.

The fallback also verifies deterministic algebra: the age-reward identity, the remainder value $1/240$, the implication of the exponential lower bounds for $29/6000$, the rational clock comparison, and the square-gap bound for every integer $n\geq1$. This does not prove that a stochastic response satisfies the algebraic premises. Expected-rejection controls exclude an unsupported finite-state instance on $\R$, the false equation $\beta=0$ for the exact witness, and the reversed clock inequality. Source preservation and byte-for-byte regeneration checks accompany the build receipts.

The attempted diffuse bounded-expectation repair did not complete: the required Bochner-integral source closure had 217 uncached modules in the scoped environment. No continuous invariant probability construction, filtering theorem, homogenization theorem, channel likelihood theorem or continuum residual-to-error enclosure is formalized. A future proof must construct the appropriate bounded expectation and discharge the actual invariant-law and analytic premises, not merely add another numerical order check.

\section{Conditional harmonic energy and the all-history bound}\label{app:filter-bound}
If $d=D(Q\Vert\Ucirc)=\infty$, uniform phase gives $\E\cos\Phi_s=0$ and $|h-1|\leq\alpha$, so
\[
 |\beta|=\left|\E[(h-1)\cos\Phi_s]\right|\leq\alpha.
\]
This proves Theorem~\ref{thm:filter-bound} in that case, including singular error laws. Henceforth assume $d<\infty$, so the error law is absolutely continuous with respect to $\Ucirc$.

Let $S$ be independent of the complete frozen Brownian phase and all sensor errors, and set $\mathcal G_n=\sigma(S,\Psi_j:j\leq n)$. There is no additional state information in this sigma-field. Write
\[
 z_n=\E(e^{i\Phi_{nc}}\mid\mathcal G_n),\qquad
 z_n^-=\E(e^{i\Phi_{nc}}\mid\mathcal G_{n-1})=e^{-c}z_{n-1}.
\]
Conditional expectation is an orthogonal projection in complex $L^2$, so
\begin{equation}\label{eq:filter-energy}
 \E|z_n|^2=e^{-2c}\E|z_{n-1}|^2+\E|z_n-z_n^-|^2.
\end{equation}
For posterior and prior phase laws $P,Q$, rotating the complex integral to its real axis gives
\[
 \left|\int e^{i\phi}d(P-Q)\right|\leq2\TV(P,Q),\qquad
 \left|\int e^{i\phi}d(P-Q)\right|^2\leq2D(P\Vert Q).
\]
Thus the mean update energy is at most twice the conditional mutual information of the new reading. The additive error law has a density relative to uniform measure, and its translates all have the same finite divergence $d$. For each conditional phase prior, the joint law of phase and reading has divergence $d$ from that prior times $\Ucirc$. Data processing bounds the predictive-output divergence by $d$, so its expectation is finite as well. The finite-entropy chain rule therefore makes the following subtraction legitimate:
\begin{equation}\label{eq:filter-info}
 I(\Phi_{nc};\Psi_n\mid\mathcal G_{n-1})
 =d-\E D(\mathcal L(\Psi_n\mid\mathcal G_{n-1})\Vert\Ucirc)\leq d.
\end{equation}
It does not assume a uniform conditional prior. If stationary boundary energy is $M=\E|z_n|^2$, \eqref{eq:filter-energy} gives $(1-e^{-2c})M\leq2d$. At age $r\in[0,c)$ the conditional harmonic is $e^{-r}z_n$, since the controller has obtained no new observation. Hence its squared norm averaged over age is
\[
 \frac{M}{c}\int_0^ce^{-2r}dr\leq\frac dc.
\]
The unconditional phase is uniform and $h$ is measurable from the allowed information. Therefore
\[
 \beta=\E[(h-1)\operatorname{Re}\E(e^{i\Phi_s}\mid\mathcal G_s)],
\]
and Cauchy--Schwarz proves Theorem~\ref{thm:filter-bound}. The same argument applies to a two-sided observation history: the circle is a standard Borel space, conditional probabilities exist, and the Brownian prediction identity survives conditioning on the entire past. Equivalently, increase finite past windows and use $L^2$ martingale convergence. The rate bound does not require a unique invariant law for the controller.

\section{Estimator and continuous actuator construction}\label{app:filter-construction}
For centered Gaussian phase error, $\E(e^{iE})=\rho=e^{-v/2}$. Conditional on all phase samples, sensor residuals $\cos(\Phi_j+E_j)-\rho\cos\Phi_j$ are centered and independent. Uniform phase gives their unconditional variance $(1-\rho^2)/2$. They are orthogonal to the latent phase-window bias. Thus the estimator $A_n$ in \eqref{eq:filter-command} obeys
\begin{align}
 \E|A_n-\cos\Phi_n|^2
 &\leq \frac{1-\rho^2}{2m\rho^2}
       +\frac1m\sum_{j=0}^{m-1}\E|\cos\Phi_{n-j}-\cos\Phi_n|^2\notag\\
 &=\frac{1-\rho^2}{2m\rho^2}
       +\frac1m\sum_{j=0}^{m-1}(1-e^{-jc})\notag\\
 &\leq\frac{1-\rho^2}{2m\rho^2}+\frac{(m-1)c}{2}\leq\frac5{128}.
\end{align}
Here $m\rho^2\geq16$ and $(m-1)\rho^2<16$, including integral ceiling endpoints. Projection onto $[-1,1]$ does not enlarge squared distance to $\cos\Phi_n$. Since $\E\cos^2\Phi_n=1/2$,
\[
 \E[g_n\cos\Phi_n]\geq\frac12-\sqrt{\frac5{256}}
 =\frac12-\frac{\sqrt5}{16}\geq\frac14.
\]
The common transformation $\Phi\mapsto\Phi+\pi$ preserves the driving law and flips every cosine reading and command, so $\E g_n=0$. Between observations, the Brownian semigroup gives
\[
 C_g:=\nu(g\cos\Phi)=\frac{1-e^{-c}}{c}\E[g_n\cos\Phi_n]\geq\frac18,
\]
because $0<c\leq1/1024$ and $(1-e^{-c})/c\geq1/2$ for $c\leq1$. This is a suspension average, not an endpoint value.

A two-sided stationary Brownian phase and IID marks define the finite-window command. The unique bounded pullback actuator is
\[
 h_s=1+\alpha\int_0^\infty e^{-r}g_{s-r}dr.
\]
It stays in $[1-\alpha,1+\alpha]$ and has mean one. The Markov property of the phase gives $\E[g_{s-r}\cos\Phi_s]=e^{-r}C_g$. Bounded Fubini therefore yields $\beta=\alpha C_g/2\geq\alpha/16$. This proves the construction and normalization in Theorem~\ref{thm:filter-rate}. The information inequality then implies $Rd\geq1/256$ for that target; inserting \eqref{eq:noise} proves its necessary rate.

\section{Uniform physical join for a growing register}\label{app:uniform-filter}
We prove Theorem~\ref{thm:uniform-filter} with constants independent of the finite noise variance at each $k$. Put $a=1-\alpha$, $b=1+\alpha$ and $B=5b$. At fixed $k$, the register is finite and the observation grid is locally finite. Between observations,
\[
 h_{u_n+r/k^2}=M_n+(h_{u_n}-M_n)e^{-r},\qquad 0\leq r\leq c_k.
\]
The source drift is smooth with bounded amplitude and finite, possibly $k$-dependent, Lipschitz constant. A strong solution is constructed recursively cell by cell. Since $a\leq h\leq b$, the inverse physical clock is nondegenerate. Zero padding requires no inaccessible prehistory.

\subsection{Uniform integrated frozen transients}
Suppress the $k$ subscript. The construction satisfies
\[
 c\leq1/1024,\qquad H:=mc<1/64+c\leq17/1024<1.
\]
Choose $L=\lceil1/c\rceil c$, so $1\leq L<1+c<6/5$ and macro endpoints lie on the sensor grid. The circle heat kernel relative to uniform probability is
\[
 p_L(x,y)=1+2\sum_{n\geq1}e^{-n^2L}\cos(n(y-x))\geq1/5.
\]
Indeed $n^2\geq1+3(n-1)$, $e^{-1}\leq3/8$ and $e^{-3}\leq1/16$ imply $\sum_{n\geq1}e^{-n^2L}\leq2/5$. The two exponential estimates follow from the positive series for $e$.

Couple phase endpoints at each macro time using the common uniform component. Before meeting, conditional Brownian bridges realize the entire segment paths; fresh marks can be shared and are independent of these segments. Each marginal has its correct Brownian path and mark law, even though the coupling inside a bridge need not be coadapted. After phase meeting, synchronize all future Brownian increments and marks. The meeting time $\tau$ is dominated by $L$ times a geometric variable of success probability $1/5$, so $\E\tau\leq5L<6$. Within at most $H$ further time the registers coincide. Their commands then coincide and the actuator discrepancy contracts at rate one.

Couple any initial frozen state to the stationary boundary law. For $r_1=h$, $r_2=h\cos\Phi$ and $r_3=|M-h|$, this gives
\begin{equation}\label{eq:filter-coupling}
 \E\int_0^\infty|r_j(S_s)-r_j(S_s^*)|ds\leq24.
\end{equation}
For $r_2$, before phase meeting the discrepancy is at most $2b$, after meeting and before flush it is at most $2\alpha$, and afterward at most $2\alpha e^{-(s-\tau-H)}$. Thus $2b\E\tau+2\alpha(H+1)\leq20$ suffices. The other rewards have no larger bound. A whole number $N$ of cells has stationary integrated mean exactly $Nc\,\bar r_j$, where $\bar r_1=1$, $\bar r_2=\beta_k$ and $\bar r_3=V_k$. The periodic age coordinate causes no error. Consequently
\begin{equation}\label{eq:filter-frozen-bias}
 \left|\E_x\int_0^{Nc}(r_j-\bar r_j)ds\right|\leq24.
\end{equation}

\subsection{A conditional drift-removal comparison}
Condition on the full physical/controller history at a slow block start $u_0$ on the grid. Let $P$ be the true future law. Remove only the operational visible drift $hF_x$ to obtain $Q$, leaving the hidden-coordinate drift rule, controller and mark law unchanged. The diffusion coefficient is $\sqrt2$ and $|hF_x|\leq B$. Girsanov's theorem and bounded exponential-martingale normalization~\cite[Section 4.3]{lalley2016} give
\begin{equation}\label{eq:filter-block-kl}
 D(P\Vert Q)\leq B^2\delta/4,
 \qquad\TV(P,Q)\leq B\sqrt\delta/(2\sqrt2).
\end{equation}
These compare the complete block experiment, not only phase endpoints.

For clarity about the independent errors, first condition on their entire future mark sequence and any independent controller seed. The visible drift is Brownian-adapted for each such sequence: only readings already reached by the causal controller are used. Bounded drift ensures Novikov and conditional likelihood normalization. The new full Brownian vector is standard conditional on this initial mark field, so the unchanged mark law remains independent of it after integration. Only then apply the IID frozen model. No realized endogenous observations or state-dependent schedule are held fixed under the wrong measure. Under $Q$, the visible phase is autonomous Brownian; the hidden coordinate may depend on it but cannot feed back into its removed drift.

For a raw reward integral $J_j=\int_{u_0}^{u_0+\delta}r_jdu$ over whole cells, $|J_j|\leq b\delta$, since $2\alpha\leq b$ for $r_3$. Combining \eqref{eq:filter-frozen-bias}, bounded-test TV and \eqref{eq:filter-block-kl} gives
\begin{equation}\label{eq:filter-block-mean}
 \left|\E[J_j\mid\mathcal F_{u_0}]-\bar r_j\delta\right|
 \leq24/k^2+bB\delta^{3/2}.
\end{equation}
The number of sensor arrivals never appears: the readings are functions of one compared path and fresh independent marks.

\subsection{Weighted occupation and martingale problems}
Let $\delta=\lceil k/c\rceil c/k^2\in[1/k,2/k]$. Freeze an adapted weight $W$ at each block start. Assume $|W|\leq L$ and $\E|W_u-W_t|\leq C(\sqrt{u-t}+u-t)$. The conditional means in \eqref{eq:filter-block-mean} contribute at most $LU[24/(k^2\delta)+bB\sqrt\delta]$. The centered \emph{raw} block integral has conditional variance at most $b^2\delta^2$; thus its weighted martingale maximum has mean at most $2Lb\sqrt{U\delta}$. In contrast, residual integrands $r_j-\bar r_j$ have bound $2b$, used for weight freezing and partial blocks. We obtain
\begin{align}\label{eq:filter-uniform-bound}
 \E\sup_{t\leq U}\left|\int_0^tW_u(r_j-\bar r_j)du\right|
 &\leq LU\left[\frac{24}{k^2\delta}+bB\sqrt\delta\right]
 +2Lb\sqrt{U\delta}\notag\\
 &\quad+2bCU(\sqrt\delta+\delta)+4Lb\delta.
\end{align}
This is $O(k^{-1/2})$ uniformly in the noise sequence. Bounded Lipschitz $w(Z)$ has the required increments because the operational drift amplitude and diffusion are bounded uniformly; derivatives of the microscopic force are not used.

For a smooth compactly supported test $\psi$, use \eqref{eq:filter-uniform-bound} with weights $f\cdot\nabla\psi$ and $q\partial_y\psi$. The exact operational generator is $\Delta\psi+hf\cdot\nabla\psi+hb^k\cdot\nabla\psi$. The $O(1/k)$ parts of $b^k$ vanish directly, leaving the effective compensator $[\Delta\psi+f\cdot\nabla\psi-\varepsilon\beta_kq\partial_y\psi]du$. The reference gives $\beta=0$. Uniform bounded drift and constant diffusion give tightness; bounded test functions and generator integrals give uniform integrability. Along $\beta_k\to\beta_*$ the approximate martingale problem passes to the limit, and the effective bounded globally Lipschitz drift gives uniqueness.

The reward $h$ with weight one gives $\E\sup_{u\leq U}|t^k(u)-u|\to0$. Since $u^k(t)\leq T/a$,
\[
 \sup_{t\leq T}|u^k(t)-t|\leq\sup_{u\leq T/a}|t^k(u)-u|.
\]
Tight path moduli transfer the operational weak limits to physical time. The source witness \eqref{eq:witness} has a remainder proportional to $|\eta|$ uniformly for $\eta\in[0,\varepsilon\alpha]$. Its common sign and $\beta_*\geq\alpha/16$ give \eqref{eq:uniform-test} by taking parameter subsequences. The factor $1/128$ combines $1/16$ from the coefficient, $1/4$ from a conservative small-time gap and $1/2$ from a norm-one bounded TV test.

Finally, $N_T=1+\lfloor k^2u(T)/c_k\rfloor$ and $1/c_k=1024e^{v_k}$ prove the sample limit. Stationary integration of $d(h\cos\Phi)$ gives $\beta_k=\nu_k[(M-h)\cos\Phi]$, so $\alpha/16\leq V_k\leq2\alpha$. The variation identity is exact:
\[
 \Var_{[0,T]}h=k^2\int_0^{u(T)}|M-h|du.
\]
Apply \eqref{eq:filter-uniform-bound} to $r_3$ and use the inverse clock to obtain \eqref{eq:uniform-costs}.

\section{Nonstationary occupation obstruction}\label{app:occupation-obstruction}
Set $\Phi_s=kX_{s/k^2}\bmod2\pi$. Its fast equation is
\[
 d\Phi_s=\sqrt2\,dW_s+k^{-1}B_sds,\qquad |B_s|\leq B=bM_0.
\]
Condition on the entire physical/controller past at an arbitrary starting time $s_0$. The proof's initial information may reveal $\Phi_{s_0}$ exactly, but the conditional harmonic energy is at most one. Add only subsequent sensor readings and the independent seed to form $\mathcal G_s$, and put $z_s=\E(e^{i\Phi_s}\mid\mathcal G_s)$. Between observations, conditional It\^o expectations and bounded dominated convergence give
\[
 z'_s=-z_s+(i/k)\E[B_se^{i\Phi_s}\mid\mathcal G_s],\qquad
 (|z_s|^2)'\leq-|z_s|^2+B^2/k^2.
\]
At a reading let $z_{\rm pre}$ and $z_{\rm post}$ be the conditional harmonics immediately before and after the update, with corresponding information fields $\mathcal G_{\rm pre}\subset\mathcal G_{\rm post}$. Orthogonal projection and $|z_{\rm post}|\leq1$ give, for every error law,
\[
 \E[|z_{\rm post}-z_{\rm pre}|^2\mid\mathcal G_{\rm pre}]
 =\E[|z_{\rm post}|^2\mid\mathcal G_{\rm pre}]-|z_{\rm pre}|^2\leq1.
\]
This conditional update variance is the averaged posterior-energy increase. If $d_k<\infty$, the finite-entropy calculation in \eqref{eq:filter-info} also bounds its mean by $2d_k$. Thus the cap is $e_k=\min(2d_k,1)$, with $e_k=1$ when $d_k=\infty$, including singular error laws; no entropy subtraction is used in that case. For a fast interval of length $S$, with at most $R_kS+1$ subsequent readings,
\begin{equation}\label{eq:occupation-energy}
 \int_{s_0}^{s_0+S}\E[|z_s|^2\mid\mathcal F_{s_0}]ds
 \leq1+(R_kS+1)e_k+B^2S/k^2.
\end{equation}
An observation exactly at the starting instant is included in the initial field. Full-state conditioning is a proof step, not additional controller access.

Since $h$ is measurable in the enlarged information field and $|h|\leq b$, conditional Cauchy--Schwarz applied to \eqref{eq:occupation-energy} shows that a raw slow block integral $J=\int h\cos(kX)du$ of length $\delta$ has conditional mean bounded by $b\delta A_k(\delta)$, where
\[
 A_k(\delta)=\sqrt{R_ke_k+B^2/k^2+(1+e_k)/(k^2\delta)}.
\]
Freeze an adapted slow weight $W$ at block starts. The centered weighted block integrals form martingale differences with variance at most $L^2b^2\delta^2$. Doob, the weight increments and the final partial block give
\begin{equation}\label{eq:occupation-explicit}
 \E\sup_{t\leq U}\left|\int_0^th_uW_u\cos(kX_u)du\right|
 \leq LbU A_k(\delta)+2Lb\sqrt{U\delta}
       +bCU(\sqrt\delta+\delta)+2Lb\delta.
\end{equation}
Choose $\delta=1/k$. The cap $e_k\leq1$ makes $R_ke_k\to0$ the only needed rate condition. For the source weight $w=\tanh y$, one can take $L=1$, $B=5b$, and $C=2+17b/5$. For bounded $R_k$ and wrapped Gaussian variance $v_k$,
\[
 A_k(1/k)\leq
 \sqrt{\frac{4R_ke^{-v_k}}{1-e^{-3v_k}}+\frac{25b^2}{k^2}+\frac2k}.
\]
At physical horizon $T$ take $U=T/a$. The $y$ perturbing-drift integral is bounded by $\varepsilon$ times \eqref{eq:occupation-explicit} plus $3\varepsilon T/k$, and the $x$ component by $4\varepsilon T/k$. These are occupations of the source perturbation along each controlled process. They are not differences of two hypothesis-dependent controlled paths or a statistical-distance comparison.

\clearpage
\bibliographystyle{unsrtnat}
\bibliography{references}
\end{document}